\documentclass[12pt,reqno]{amsart}
\usepackage[a4paper,hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{mathtools,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\bC}{\mathbb{C}}
\newcommand{\bE}{\mathbb{E}}
\newcommand{\bR}{\mathbb{R}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\II}{\mathrm{II}_1}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Hom}{Hom}
\allowdisplaybreaks[2]
\title[Irreducible subfactor indices in the hyperfinite $\mathrm{II}_1$ factor]
{Algebraic properties of irreducible\\
subfactor indices in the hyperfinite $\mathrm{II}_1$ factor}
\author{Jincheng Wan}
\address{Jincheng Wan, Tsinghua University, Beijing}
\email{wanjc23@mails.tsinghua.edu.cn}
\author{Jinsong Wu}
\address{Jinsong Wu, Beijing Institute of Mathematical Sciences and Applications,
Beijing, 101408, China}
\email{wjs@bimsa.cn}
\date{}
\hypersetup{pdftitle={Algebraic properties of irreducible subfactor indices in the hyperfinite II1 factor},
pdfauthor={Jincheng Wan and Jinsong Wu}}

\begin{document}
\begin{abstract}
Let $\mathcal{C}(\mathcal{R})$ be the set of finite Jones indices of irreducible subfactors of the hyperfinite $\mathrm{II}_1$ factor $\mathcal{R}$. We prove that both $\mathcal{C}(\mathcal{R})$ and $\sqrt{\mathcal{C}(\mathcal{R})}$ are closed under addition and hence become semirings upon adjoining $0$. Every sum of $4$ or more elements of $\mathcal{C}(\mathcal{R})$ can be realized by a subfactor with principal graph $A_\infty$. We also show that the finite indices of extremal subfactors of $\mathcal{R}$ coincide with those of irreducible subfactors of $\mathcal{R}$.
\end{abstract}
\maketitle

\section{Introduction}

Let $\cR$ be the separable hyperfinite $\II$ factor. In 1983,
Jones \cite{Jones} proved that the possible finite indices of
subfactors of $\cR$ form the set
\[
 \left\{4\cos^2\frac{\pi}{n}\,\middle|\,n=3,4,\ldots\right\}
 \cup [4,\infty).
\]
Every subfactor of index less than $4$ is irreducible.
Connes asked which of the allowed values occur as indices of
irreducible subfactors of $\cR$ \cite[Problem~1]{Jones}.
For a $\II$ factor $\cM$, we follow Popa \cite[Section~2.10]{Popa}
and write $\cC(\cM)$ and $\cE(\cM)$ for the sets of finite indices
of its irreducible and extremal subfactors, respectively. We include
the trivial inclusion, so $1\in\cC(\cM)\subseteq\cE(\cM)$.

The index of a subfactor of finite depth is an algebraic integer.
In 1994, building on the work of Schou \cite{Schou}, Bisch
\cite{Bisch} obtained the first rational nonintegral index in
$\cC(\cR)$, namely $\frac{9}{2}$. Stojanovic
\cite[Theorem~2.12]{Stojanovic} later obtained the indices
$n+\frac{1}{n-2}$ for $n=5,6,7,9$.

Jones, Morrison, and Snyder \cite[Question~4.2]{JMS} asked whether
$\cC(\cR)$ is dense in some nontrivial interval. As Bisch and
C\'aceres \cite[p.~1]{BC} noted in 2025, it was still unknown
whether $\cC(\cR)$ contained an interval or even a single
transcendental number. In our earlier work \cite[Theorem~1.1]{WW},
we proved that
\[
                         [16,\infty)\subseteq\cC(\cR).
\]

In this paper we study the algebraic structure of $\cC(\cR)$.
It is well known that $\cC(\cR)$ and $\cE(\cR)$ are closed under
multiplication \cite[Section~2.10]{Popa}. We prove that $\cC(\cR)$
is also closed under the two operations
\[
          (x,y)\longmapsto x+y,\qquad
          (x,y)\longmapsto (\sqrt{x}+\sqrt{y})^2 .
\]

Examples of Deprez and Vaes \cite[Corollary~3.2]{DV} distinguish
these closure properties. For a general $\II$ factor $\cM$,
$\cC(\cM)$ can be the multiplicative semigroup
$\{1,2,4,8,\ldots\}$, which omits the sum $1+2$. It can also be
the set of all positive integers, which is closed under addition
and multiplication but does not contain $(1+\sqrt{2})^2$.

\begin{theorem}\label{thm:add}
Let $s\geq2$ and $x_1,\ldots,x_s\in\cC(\cR)$. Then
\[
                    x_1+\cdots+x_s\in\cC(\cR).
\]
In particular, $\cC(\cR)+\cC(\cR)\subseteq\cC(\cR)$ and
$\cC(\cR)\cup\{0\}$ is a subsemiring of $\bR_{\geq0}$.
\end{theorem}

We next ask which sums in Theorem~\ref{thm:add} can be realized
with the Temperley--Lieb--Jones standard invariant. Brothier and Vaes
\cite[p.~775]{BV} asked which indices greater than $4$ can be
realized by hyperfinite subfactors with principal graph $A_\infty$.
Popa \cite[Question~6.3.2]{Popa} asked whether every index in
$\cC(\cR)$ greater than $4$ admits such a realization.
Bisch and C\'aceres \cite[p.~5]{BC} answered this question
affirmatively for every index in $\cC(\cR)\cap(4,5]$ and for
$3+\sqrt{5}$.

Write $\cC_{\rm TL}(\cR)$ for the indices in $\cC(\cR)$ admitting
a realization with the Temperley--Lieb--Jones standard invariant,
with the usual quotient below $4$. For indices at least $4$
this is equivalent to having principal graph $A_\infty$.

\begin{theorem}\label{thm:tl}
Let $s\geq4$ and $x_1,\ldots,x_s\in\cC(\cR)$. Then
\[
                    x_1+\cdots+x_s\in\cC_{\rm TL}(\cR).
\]
\end{theorem}

Theorem~\ref{thm:tl} answers Popa's question affirmatively for
all such sums greater than $4$. For instance, Bisch's index
$\frac{9}{2}$ and the Jones indices below $4$ give
\[
 \frac{9}{2}+1+1+4\cos^2\frac{\pi}{n}
 =\frac{13}{2}+4\cos^2\frac{\pi}{n}
 \in\cC_{\rm TL}(\cR),\qquad n\geq3.
\]
These indices increase from $\frac{15}{2}$ to the limit
$\frac{21}{2}$. None is an algebraic integer, since
$4\cos^2\frac{\pi}{n}$ is an algebraic integer.

Taking $3$ summands equal to $1$ and using
\cite[Theorem~1.1]{WW}, we obtain
\[
                     [19,\infty)\subseteq\cC_{\rm TL}(\cR).
\]
This answers the density question of Jones, Morrison, and Snyder
\cite[Question~4.3]{JMS} for Temperley--Lieb subfactors.

We next turn to addition in $\sqrt{\cC(\cR)}$. This question
is closely related to whether passing from irreducible to
extremal subfactors enlarges the set of indices. For example,
Vaes \cite{VaesBimodules,VaesTrivial} constructed $\II$ factors
$\cM$ for which
\[
        \cC(\cM)=\{1\},\qquad \cE(\cM)=\{n^2\mid n=1,2,\ldots\}.
\]
For the hyperfinite factor, equality of the two index sets is
equivalent to closure of $\sqrt{\cC(\cR)}$ under addition. We prove
that both properties hold.

\begin{theorem}\label{thm:roots}
Every finite index extremal subfactor of $\cR$ has the same index
as an irreducible subfactor of $\cR$. Thus
\[
                       \cE(\cR)=\cC(\cR).
\]
In particular, for $x,y\in\cC(\cR)$,
\[
                 (\sqrt{x}+\sqrt{y})^2\in\cC(\cR).
\]
Consequently $\sqrt{\cC(\cR)}\cup\{0\}$ is a subsemiring of
$\bR_{\geq0}$.
\end{theorem}

Applying the square root addition law to $1$ and $\frac{9}{2}$ gives
\[
 \left(1+\sqrt{\frac{9}{2}}\right)^2
 =\frac{11}{2}+3\sqrt{2}\in\cC(\cR).
\]
This irrational index has algebraic norm $\frac{49}{4}$ over
$\mathbb{Q}$. Hence it is not an algebraic integer, and every
subfactor of this index has infinite depth.

The equality $\cE(\cR)=\cC(\cR)$ bears on the commuting square
problem posed by Popa \cite[Section~6.2.1(b)]{Popa}. He asked
whether every finite connected bipartite graph $\Lambda$ occurs
as the vertical inclusion graph of a Markov cell. Such a cell
yields an extremal subfactor of $\cR$ of index $\|\Lambda\|^2$
\cite[Sections~2.9--2.10]{Popa}. Theorem~\ref{thm:roots} gives an
irreducible realization of this index even when the subfactor
obtained from the cell is reducible.

The addition law for square roots also applies to quantum
dimensions. Vaes \cite[Proposition~7.4]{VaesOuter} proved that if
a compact quantum group acts strictly outerly on an injective
factor, then $(\dim_q u)^2\in\cC(\cR)$ for every irreducible
unitary corepresentation $u$. Under the same hypothesis,
Theorem~\ref{thm:roots} extends this conclusion to every nonzero
finite-dimensional unitary corepresentation.

\section*{Acknowledgements}
J.~Wu was supported by grants from the Beijing Institute of Mathematical
Sciences and Applications and by the National Natural Science
Foundation of China (Grant No.~12371124).

\section{Addition of indices}\label{sec:add}

We realize a sum of indices by mixing the summands of a direct sum
while preserving the conditional expectation onto the diagonal
subfactor. A single cyclic permutation of suitable projections
suffices for irreducibility. The same limit construction also
controls the higher relative commutants.

We assume that the initial factors have separable preduals and
fix a free ultrafilter $\omega$ on the positive integers.
We identify each tracial von Neumann algebra $\cM$ with its
constant copy in the tracial ultrapower $\cM^\omega$ and write
$\cM_\omega=\cM'\cap\cM^\omega$ for its central sequence algebra.
We allow equality in the notation $\cN\subset\cM$.
For a finite index inclusion of $\II$ factors, $\tau$ and $\tau_1$
denote the normalized traces on the ambient factor and its basic
construction, respectively, and also their ultrapower traces.
We write $\bE_{\cN}$ for the trace-preserving conditional expectation
onto $\cN$ and $\bE_{\cN^\omega}$ for its coordinatewise extension.
We denote the index by $\delta^2$ with $\delta>0$ and the support
projection of a positive operator $a$ by $s(a)$.

\subsection{A compression by a central sequence}
The argument below uses local compression and orthogonal sums of
projections. For related arguments in the theory of tensor category
actions see \cite[Lemmas 2.19--2.21]{Tomatsu}. We prove the
compression needed here directly.

\begin{lemma}\label{lem:compression}
Let $\cN\subseteq\cM\simeq\cR$ be irreducible with
$[\cM:\cN]=\delta^2<\infty$, and let
$\cM_1=\langle\cM,e_{\cN}\rangle$ be the basic construction.
There exists a projection $p\in\cM_\omega$ such that
\begin{equation}\label{eq:compression}
 0<\tau(p)\leq\frac{1}{2\delta^2},\qquad
 pe_{\cN}p=\delta^{-2}p\quad\text{in } \cM_1^\omega.
\end{equation}
Then $q=\delta^2\bE_{\cN^\omega}(p)$ is a projection in $\cN_\omega$,
$p\leq q$, and
\[
 \phi:\cM\longrightarrow q\cN^\omega q,\qquad
 \phi(x)=\delta^2 \bE_{\cN^\omega}(px)
\]
is a normal injective $*$-homomorphism with $\phi(n)=nq$ for $n\in \cN$
and $\tau(\phi(x))=\tau(q)\tau(x)$ for $x\in \cM$.
\end{lemma}

\begin{proof}
Put $e=e_{\cN}$ and $Y=e-\delta^{-2}1$.
We use $\bE_{\cM^\omega}(Y)=0$ and
$eze=\bE_{\cN^\omega}(z)e$ for $z\in \cM^\omega$.

\noindent\emph{The relative commutant of $\cM_\omega$.}
We claim that
\begin{equation}\label{eq:relative}
                    (\cM_\omega)'\cap \cM_1^\omega=\cM.
\end{equation}
Take an increasing sequence of full matrix algebras $\cA_k\subset \cM$
with weakly dense union. Set $\cT_k=\cA_k'\cap \cM$. Since
$\cM'\cap \cM_1=\bC1$ by dual irreducibility and $\cM=\cA_k\bar\otimes \cT_k$, the
matrix decomposition of $\cM_1$ over $\cA_k$ gives $\cT_k'\cap \cM_1=\cA_k$.

For $z=(z_\ell)_\omega\in (\cM_\omega)'\cap \cM_1^\omega$ we have
\[
 \lim_{k\to\infty}\lim_{\ell\to\omega}
         \sup_{u\in\cU(\cT_k)}\|[u,z_\ell]\|_2=0.
\]
Otherwise some $\eta>0$ would be exceeded by the supremum on an
$\omega$-large set for each $k$. At coordinate $\ell$ take the largest
such $k\leq \ell$ and a unitary witnessing this inequality, using $1$
if there is no such $k$. The chosen indices tend to infinity along
$\omega$, so the resulting unitary belongs to $\cM_\omega$ and fails to
commute with $z$. This is impossible.
Taking the element of least $L^2$-norm in the closed convex hull
of the $\cU(\cT_k)$-orbit of $z_\ell$ gives
\[
 \|z_\ell-\bE_{\cA_k}(z_\ell)\|_2
 \leq\sup_{u\in\cU(\cT_k)}\|[u,z_\ell]\|_2 .
\]
Since $\cA_k^\omega=\cA_k$, this shows $z\in \cM$. The reverse containment
is immediate. Thus $Z(\cM_\omega)\subseteq \cM\cap \cM'=\bC1$. For each fixed
matrix size, taking a unital copy of that matrix algebra in every
$\cT_k$ gives a unital copy in $\cM_\omega$. Hence $\cM_\omega$ is a $\II$ factor.

\noindent\emph{Local compression.}
Given $0\ne r\in \cM_\omega$ a projection and $\varepsilon>0$, we claim
that some nonzero projection $f\leq r$ in $\cM_\omega$ satisfies
\begin{equation}\label{eq:small}
                    \|fYf\|_2^2\leq\varepsilon^2\tau(f).
\end{equation}
By \eqref{eq:relative}, $(r\cM_\omega r)'\cap r\cM_1^\omega r=r\cM$.
To see the corner identity, take partial isometries $v_i\in \cM_\omega$
with $v_1=r$, $v_i^*v_i\leq r$ and mutually orthogonal final
projections summing to $1$. A finite family suffices by comparison
of traces. If $z$ commutes with $r\cM_\omega r$ in $r\cM_1^\omega r$,
then $\sum_i v_izv_i^*$ commutes with $\cM_\omega$ since
$v_i^*\cM_\omega v_j\subseteq r\cM_\omega r$. Its compression by $r$ is $z$.

Write $y=rYr$. As $\bE_{\cM^\omega}(Y)=0$, we have $y\perp r\cM$.
The closed convex hull of the $\cU(r\cM_\omega r)$-orbit of $y$ therefore
contains $0$. Indeed its unique element of least $L^2$-norm lies
in $r\cM$ and is orthogonal to $r\cM$. If $y\ne0$, choose a unitary
$u=\sum_j\zeta_j r_j$ of finite spectrum in $r\cM_\omega r$ such that
$\operatorname{Re}\langle uyu^*,y\rangle\leq\frac{1}{2}\|y\|_2^2$.
This is possible by first obtaining a strict inequality and
approximating in operator norm. Orthogonality of the matrix blocks
$r_iyr_j$ yields
\[
 \|y\|_2^2\leq\|uy-yu\|_2^2
 \leq4\left(\|y\|_2^2-\sum_j\|r_jyr_j\|_2^2\right).
\]
For some $j$ we thus have
\[
  \frac{\|r_jYr_j\|_2^2}{\tau(r_j)}
        \leq\frac{3}{4}\frac{\|rYr\|_2^2}{\tau(r)}.
\]
Iteration proves \eqref{eq:small}, with immediate termination
if a compression is $0$.

\noindent\emph{A uniform trace bound.}
For a projection $f\in \cM_\omega$ set
\[
 a_f=s(\bE_{\cN^\omega}(f)),\qquad
 t_f=\bigvee_{u\in\cU(\cM)}ua_fu^*.
\]
Then $a_f\in \cN_\omega$ by bimodularity, and $f\leq a_f$
by faithfulness of the expectation. The join is in $\cM_\omega$ since it
is invariant under conjugation by $\cU(\cM)$. The support of $efe$
is $a_fe$, which is equivalent to the support of $fef$ by polar
decomposition. Hence
\[
              \delta^{-2}\tau(a_f)=\tau_1(a_fe)\leq\tau(f).
\]
Choose a finite right module basis $b_1,\ldots,b_m$ of $\cM$ over
$\cN$ as in \cite[Proposition 1.3]{PP}. Writing
$x=\sum_j b_j n_j$ with $n_j\in \cN$ gives
$xa_f=\sum_j b_ja_fn_j$. The range of each $ua_f$, $u\in\cU(\cM)$,
is therefore contained in the closed span of the ranges of the
$b_ja_f$. Comparison of left and right supports gives
\begin{equation}\label{eq:tracebound}
 t_f\leq\bigvee_{j=1}^m s(b_ja_fb_j^*),\qquad
 \tau(t_f)\leq m\tau(a_f)\leq m\delta^2\tau(f).
\end{equation}

For fixed $\varepsilon>0$, take a maximal family of nonzero
projections $f_i\in \cM_\omega$ satisfying \eqref{eq:small} with the $a_{f_i}$
mutually orthogonal. Such a family exists by Zorn's lemma and is at
most countable by finiteness of the trace. If
$r=1-\bigvee_i t_{f_i}\ne0$, choose $0\ne f\leq r$ as in
\eqref{eq:small}. Since $f\perp a_{f_i}$, bimodularity gives
$a_f\perp a_{f_i}$ for every $i$, a contradiction. It follows from
\eqref{eq:tracebound} that $p_\varepsilon=\sum_i f_i$ satisfies
$\tau(p_\varepsilon)\geq\frac{1}{m\delta^2}$. Each $a_{f_i}$ commutes
with $e$, so $f_iYf_j=0$ for $i\ne j$. Thus
\[
 \|p_\varepsilon Yp_\varepsilon\|_2^2
     =\sum_i\|f_iYf_i\|_2^2\leq\varepsilon^2\tau(p_\varepsilon).
\]
Choose a countable $L^2$-dense set in the unit ball of $\cM$.
From a projection lift of $p_{\frac{1}{k}}$ select one coordinate $g_k$
with trace at least $\frac{1}{2m\delta^2}$, with $\|g_kYg_k\|_2<\frac{2}{k}$,
and with commutators of $L^2$-norm less than $\frac{1}{k}$ against the
first $k$ elements of the dense set. Projection lifts can be obtained
by cutting self-adjoint lifts at $\frac{1}{2}$. Then $p=(g_k)_\omega\in \cM_\omega$
is nonzero and $pYp=0$. Passing to a smaller nonzero projection
in the diffuse factor $\cM_\omega$ preserves this identity and gives the
upper trace bound in \eqref{eq:compression}.

\noindent\emph{The homomorphism.}
We have $\phi(x)e=\delta^2 epxe$ and, since $p$ commutes with $\cM$,
\[
 \phi(x)\phi(y)e
   =\delta^4 epxe pye
   =\delta^4 ex(pep)ye
   =\delta^2 epxye=\phi(xy)e.
\]
The map $a\mapsto ae$ is faithful on $\cN^\omega$, so $\phi$ is
multiplicative. It preserves adjoints because $px=xp$. Therefore
$q=\phi(1)$ is a projection. Its support is $a_p$, whence $p\leq q$.
Bimodularity gives $\phi(n)=nq=qn$ for $n\in \cN$. The functional
$x\mapsto\tau(px)$ is a normal trace on the factor $\cM$, so
$\tau(\phi(x))=\delta^2\tau(p)\tau(x)=\tau(q)\tau(x)$. This yields
normality and injectivity. Moreover,
\[
             p\phi(x)=px=\phi(x)p\qquad (x\in \cM).
\]
Indeed $\bE_{\cN^\omega}((px-p\phi(x))^*(px-p\phi(x)))=0$ by
multiplicativity, and taking adjoints gives the other equality.
\end{proof}

\subsection{A spanning property of the compression}

Fix a right basis $(v_a)$ of $\cM$ over $\cN$ as in
Lemma~\ref{lem:compression}. The left basis expansion of $p$ gives
\[
                p=\delta^{-2}\sum_a\phi(v_a)v_a^*.
\]
The compression replaces the whole $\cM$-variable by the single
projection $p$. To recover this variable we insert a unitary
between $\phi(v_a)$ and $v_a^*$ in each term. The right
$\cN^\omega$-span of the resulting vectors is $L^2$-dense in
$qL^2(\cM^\omega)$.

\begin{lemma}\label{lem:twist}
With the notation of Lemma~\ref{lem:compression}, for each
$V\in\cU(q\cN_\omega q)$ set
\[
                Z(V)=\delta^{-2}\sum_a\phi(v_a)Vv_a^* .
\]
The right $\cN^\omega$-module generated by the $Z(V)$ is
$L^2$-dense in $qL^2(\cM^\omega)$.
\end{lemma}

\begin{proof}
Put $\cD_1=\cN'\cap \cM_1$, $\cB=\cN\vee \cD_1$ and $e=e_{\cN}$. We first have
\[
                 (\cN_\omega)'\cap \cM_1^\omega=\cB=\cN\bar\otimes \cD_1 .
\]
Indeed, for a full matrix algebra $\cA\subset \cN$ the commutant of
$\cA'\cap \cN$ in $\cM_1$ is $\cA\vee \cD_1$. Apply the argument of
\eqref{eq:relative} to a matrix exhaustion of $\cN$, using that
$\cA\vee \cD_1$ is finite dimensional. The tensor product assertion
follows from factoriality of $\cN$ and the product trace. The same
argument with $\cM_1$ replaced by $\cN$ shows that $\cN_\omega$ is a factor.
Hence the commutant of $q\cN_\omega q$ in $q\cM_1^\omega q$ is $q\cB$, by
the corner argument in Lemma~\ref{lem:compression}.

Average the finite tuple $(qv_a^*ev_bq)_{a,b}$ simultaneously
under conjugation by $\cU(q\cN_\omega q)$. Its projection onto the fixed
space has entries $q\bE_{\cB}(v_a^*ev_b)$. Indeed $q$ commutes with $\cB$
and its expectation onto the constant copy of $\cM_1$ is
$\tau(q)1$, since $q\in \cN^\omega$ commutes with $\cN$.
Taking convex combinations converging to the projection in
$L^2$ shows that the closed convex hull of the $Z(V)eZ(V)^*$
contains
\[
       \delta^{-4}\sum_{a,b}
            \phi(v_a) \bE_{\cB}(v_a^*ev_b) \phi(v_b)^* .
\]
Since $\cD_1$ is finite dimensional, expanding in a fixed basis of
$\cD_1$ gives $\cB^\omega=\cN^\omega\vee\cD_1$. We have
\[
 \bE_{\cB^\omega}|_{\cM_1}=\bE_{\cB},\qquad
 \bE_{\cB^\omega}|_{\cM^\omega}=\bE_{\cN^\omega}.
\]
Indeed, products $yz$ with $y\in \cN^\omega$ and $z\in \cD_1$ span
an $L^2$-dense subspace of $\cB^\omega$. Their expectations onto
$\cM_1$ and $\cM^\omega$ are $\bE_{\cM_1}(y)z\in \cB$ and
$y\bE_{\cM}(z)\in \cN^\omega$, respectively, since $\bE_{\cM_1}(y)\in \cN$
and $\bE_{\cM}(z)\in \cN'\cap \cM=\bC1$. The two identities follow
by orthogonality. As $\phi(v_a)\in \cN^\omega$,
the expansion of $p$ identifies the sum in the closed convex hull with
\[
 \bE_{\cB^\omega}(pep)=\delta^{-2}\bE_{\cN^\omega}(p)=\delta^{-4}q.
\]
For $x\in \cM^\omega$ multiply the convex combinations on the right
by $xe$. Since $eze=\bE_{\cN^\omega}(z)e$ and
$\|ze\|_{2,\tau_1}=\delta^{-1}\|z\|_2$ for $z\in \cM^\omega$,
the corresponding convex combinations of
$Z(V)\bE_{\cN^\omega}(Z(V)^*x)$ converge in $L^2$ to $\delta^{-4}qx$.
This proves the density assertion.
\end{proof}

\subsection{Passage to the limit}\label{sec:passage}

Consider a finite family of irreducible finite index inclusions
$\cA\subset\cB_i$ of hyperfinite $\II$ factors. Put
\[
 x_i=[\cB_i:\cA],\qquad \delta^2=\sum_{i=1}^s x_i,\qquad
 \cB=\bigoplus_{i=1}^s\cB_i .
\]
Embed $\cA$ diagonally in $\cB$. For $b=(b_i)_i\in\cB$ put
\[
 \bE_{\cA}(b)=\sum_{i=1}^s\frac{x_i}{\delta^2}\bE_{\cA}^{(i)}(b_i),
 \qquad \tau_{\cB}=\tau_{\cA}\circ\bE_{\cA},
\]
where $\bE_{\cA}^{(i)}$ is the trace-preserving conditional
expectation from $\cB_i$ onto $\cA$. With $\tau_{\cB_i}$ the
normalized trace on $\cB_i$, define the column vector of component
traces and its extension to $\cB^\omega$ by
\[
 \mathbf t(b)=\big(\tau_{\cB_i}(b_i)\big)_{i=1}^s,\qquad
 \mathbf t^\omega\big((b^{(n)})_\omega\big)
       =\lim_{n\to\omega}\mathbf t(b^{(n)}).
\]

For this inclusion and for finite index inclusions of factors put
\[
 \cF_k(\cA,\cB)=\Hom_{\cA\text{-}\cA}
 \big(L^2(\cB)^{\otimes_{\cA} k},L^2(\cA)\big),\qquad k\geq1 .
\]
We write $F(b_1,\ldots,b_k)$ for the value of $F$ on an elementary
tensor. For an irreducible inclusion $\cN\subset \cM$, we have
\[
 \dim\cF_k(\cN,\cM)=\dim(\cN'\cap \cM_{k-1}),
\]
where $\cM_0=\cM$ and $(\cM_j)_{j\geq0}$ is the Jones tower of
$\cN\subset\cM$. Indeed the central vectors in the $k$th tensor
power identify with $\cN'\cap\cM_{k-1}$ by
\cite[Theorem~4.1.10 and Corollary~4.1.11]{JonesPA}.
Taking the $\cN$-valued inner product against such a vector gives
the corresponding bimodule map, as explained below.

\begin{theorem}\label{thm:limit}
Let $\cA\subset\cB=\bigoplus_{i=1}^s\cB_i$ be the diagonal inclusion
above, with each $\cA\subset\cB_i$ irreducible and with trace
weights $\frac{x_i}{\delta^2}$. Suppose that a unital normal embedding
$\Psi\colon \cB\to\cB^\omega$ fixes $\cA$ pointwise and satisfies
\[
 \bE_{\cA^\omega}\Psi=\bE_{\cA},\qquad \mathbf t^\omega\Psi=T\mathbf t
\]
for a primitive stochastic matrix $T$. There is an irreducible
inclusion $\cN\subset \cM\simeq \cR$
of index $\delta^2$ and, for every $k\geq1$, a linear isometric
embedding $\cF_k(\cN,\cM)\to\cF_k(\cA,\cB)$ for the Hilbert--Schmidt
norms in \eqref{eq:norm}. Each form $F$ in the image satisfies
\begin{equation}\label{eq:passage}
 F(b_1,\ldots,b_k)=G^\omega(\Psi(b_1),\ldots,\Psi(b_k))
 \qquad (b_i\in \cB)
\end{equation}
for some $G\in\cF_k(\cA,\cB)$.
\end{theorem}

\begin{proof}
The matrix $T$ mixes the summands and gives irreducibility.
For the higher relative commutants we compare a single form at
two consecutive stages. The two limits of these approximations
will be $F$ and $G$ in \eqref{eq:passage}.

Take a finite right basis $(v_j)$ so that
$b=\sum_jv_j \bE_{\cA}(v_j^*b)$ by \cite[Proposition~1.3]{PP}.
For the direct sum, multiply the basis in $\cB_i$ by
$\frac{\delta}{\sqrt{x_i}}$. The elementary tensors of basis elements form
a right basis $(W_j)$ of the tensor power. Every bounded right
$\cA$-module map $L\colon L^2(\cB)^{\otimes_{\cA} k}\to L^2(\cA)$
is of the form $L=L_\xi$, where $\xi$ is a finite sum of bounded
elementary tensors and
\[
 L_\xi(\eta)=\langle\xi,\eta\rangle_{\cA}
 \qquad\text{for every bounded elementary tensor }\eta.
\]
Indeed, $L(W_j)$ is a bounded right vector in $L^2(\cA)$, hence
belongs to $\cA$, and we can take $\xi=\sum_j W_j L(W_j)^*$. Thus
\begin{equation}\label{eq:norm}
 \|L_\xi\|_{\rm HS}^2=\sum_j\|L_\xi(W_j)\|_2^2=\|\xi\|_2^2,\qquad
 \|L_\xi(b_1,\ldots,b_k)\|_2
 \leq\|\xi\|_2\prod_i\|b_i\|.
\end{equation}
Here the Hilbert--Schmidt norm uses the unnormalized right module
trace. For the inequality take the adjoint of the right module map
$a\mapsto (b_1\otimes_{\cA}\cdots\otimes_{\cA} b_k)a$.
For $\xi=y_1\otimes_{\cA}\cdots\otimes_{\cA} y_k$, set
\[
 a_0=1,\qquad a_i=\bE_{\cA}(y_i^*a_{i-1}b_i).
\]
Then $L_\xi(b_1,\ldots,b_k)=a_k$. The same formulas define
the coordinatewise extension to the ultrapower. They are uniformly
continuous in the $L^2$-norm on bounded sets.

The central vectors in the Hilbert space completion under
\eqref{eq:norm} give exactly $\cF_k(\cA,\cB)$. Indeed in finite right
module coordinates a central column $\xi$ has $\xi^*\xi$ central
in $L^1(\cA)$, hence scalar. In particular $\xi$ is bounded. The
central subspace is finite dimensional by bifiniteness. Averaging
over the unitary groups of increasing full matrix subalgebras
generating $\cA$ converges strongly to the projection onto this
subspace.

\smallskip
\noindent\emph{Choice of embeddings.}
For a full matrix algebra $\cP\subset \cA$, we can represent
$\Psi$ by embeddings $\psi\colon \cB\to \cB$ fixing $\cP$ with
$\mathbf t\psi=T\mathbf t$. Indeed, in each target summand
take corners with traces given by the corresponding row of $T$
and map the source factors onto the nonzero corners.
The weights $\frac{x_i}{\delta^2}$ are stationary since $\bE_{\cA^\omega}\Psi=\bE_{\cA}$.
Conjugate the resulting embedding to fix $\cP$. On each finite
dimensional subalgebra of $\cB$ containing $\cP$ this embedding
and $\Psi$ are unitarily conjugate in $\cB^\omega$ by matching
matrix units in each summand. The unitary commutes with $\cP$ and
lifts to unitaries in $\cP'\cap \cB$ by averaging over $\cU(\cP)$ and
using polar decomposition. A diagonal choice along an exhaustion
of $\cB$ by such algebras proves the assertion. In particular we can
approximate finitely many scalar expressions involving fixed
elements, their images, products, adjoints, $\bE_{\cA}$ and the trace.

Take successive copies of $\cB$ with connecting maps $\psi_n$.
In each copy use the same countable $L^2$-dense lists in the
balls of positive integral radii and in the positive unit ball.
At stage $n$ take a norm-compact set $K_n$ containing the $v_j$
and the first $n$ terms of each list of radius at most $n$ from
each of the first $n$ copies, carried forward to this stage.

Put $\varepsilon_n=2^{-n}$. Choose $\cP_n$ successively along an
increasing exhaustion of $\cA$ by full matrix algebras so that
for $b\in K_n$,
\begin{equation}\label{eq:matrix}
 \|\bE_{\cP_n}(b)-\bE_{\cA}(b)\|_2+
 \|\bE_{\cP_n'\cap \cB}(b)-\bE_{Z(\cB)}(b)\|_2<\varepsilon_n .
\end{equation}
Here $\cA'\cap \cB=Z(\cB)$. For $k\leq n$ also require that averaging
$L_\xi$ over $\cU(\cP_n)$ differs from its projection onto
$\cF_k(\cA,\cB)$ by less than $\varepsilon_n$ in Hilbert--Schmidt
norm whenever $\xi$ is a sum of at most $n$ elementary tensors
with entries in $K_n$. This is possible by compactness.

Let $C_n$ consist of all expressions of length at most $n$
in $K_n$ and the unit ball of $\cP_n$ formed using products,
adjoints and $\bE_{\cA}$, including the entries and all subexpressions.
Choose $\psi_n$ fixing $\cP_n$ as above with
$\|\bE_{\cA}\psi_n(b)-\psi_n \bE_{\cA}(b)\|_2<\varepsilon_n$ on $C_n$.
For each $k\leq n$ and each basis tuple $W=(v_{j_1},\ldots,v_{j_k})$ require
\begin{equation}\label{eq:test}
 \left|\|\psi_n(F(W))-G(\psi_n W)\|_2
       -\|F(W)-G^\omega(\Psi W)\|_2\right|<\varepsilon_n
\end{equation}
for $F,G$ in the Hilbert--Schmidt ball of radius $n$ in
$\cF_k(\cA,\cB)$. Since $\Psi$ fixes $\cA$, the basis formulas and
compactness of $C_n$ and these balls give a common choice of
coordinate. Include $\psi_n(C_n)$ in $K_{n+1}$.

\smallskip
\noindent\emph{The index.}
Write $j_n$ for the maps into the tracial inductive limit $\cM$
and set $\cN=(\bigcup_n j_n(\cP_n))''$. Then $\cN\simeq \cA$ and $\cM$ is
hyperfinite by finite set approximation. For $b$ on a dense list
in copy $r$, let $b_n$ be its image in copy $n\geq r$. Then
$j_r(b)=j_n(b_n)$ and $b_n\in K_n$ for all sufficiently large $n$.
Since $j_n(\cP_n)\subseteq\cN$, averaging over $\cU(j_n(\cP_n))$
and applying \eqref{eq:matrix} give
\[
\begin{aligned}
 \|\bE_{\cN'\cap\cM}(j_r(b))-\tau_{\cB}(b)1\|_2
 &\leq\|\bE_{\cP_n'\cap\cB}(b_n)-\tau_{\cB}(b)1\|_2\\
 &\leq\varepsilon_n+\|\bE_{Z(\cB)}(b_n)-\tau_{\cB}(b)1\|_2 .
\end{aligned}
\]
The coordinates of $\bE_{Z(\cB)}(b_n)$ form the vector
$\mathbf t(b_n)=T^{n-r}\mathbf t(b)$. Since $T$ is primitive with
stationary weights $\frac{x_i}{\delta^2}$, each coordinate tends
to $\tau_{\cB}(b)$. By density $\cN'\cap\cM=\bC1$.

For $b\in C_n$ we have
\begin{equation}\label{eq:expect}
  \|\bE_{\cN}(j_n b)-j_n \bE_{\cA}(b)\|_2\leq\sum_{m\geq n}\varepsilon_m .
\end{equation}
Indeed, writing $b_n=b$ and $b_{m+1}=\psi_m(b_m)$, we have
$b_m\in C_m$ since $\psi_m(C_m)\subseteq K_{m+1}$. Thus
\[
 \|j_{m+1}\bE_{\cA}(b_{m+1})-j_m\bE_{\cA}(b_m)\|_2<\varepsilon_m .
\]
By \eqref{eq:matrix}, $j_m\bE_{\cA}(b_m)$ differs from
$\bE_{j_m(\cP_m)}(j_n b)$ by less than $\varepsilon_m$ in $L^2$.
Summing and letting $m\to\infty$ proves \eqref{eq:expect}.
Carrying the positive lists forward and using density shows that
$\bE_{\cA}\geq c\,\id$ implies $\bE_{\cN}\geq c\,\id$. Conversely, if
$\bE_{\cN}\geq c\,\id$, then for $b$ on the common positive list
and $a\in \cB_+$,
\[
 \tau_{\cB}(a\bE_{\cA}(b))
 =\lim_n\tau(j_n(a)\bE_{\cN}(j_n(b)))\geq c\tau_{\cB}(ab).
\]
Hence $\bE_{\cA}\geq c\,\id$ by density. Testing on one summand at a
time gives the best constant
$\min_i\frac{x_i}{\delta^2}x_i^{-1}=\delta^{-2}$ for $\bE_{\cA}$,
so $[\cM:\cN]=\delta^2$ by \cite[Theorem~2.2]{PP}.

\smallskip
\noindent\emph{The higher relative commutants.}
For $L\in\cF_k(\cN,\cM)$ write $L=L_\xi$ with $\xi$ a sum of $r$
bounded elementary tensors. Approximate the entries in $L^2$ by
elements of $j_n(K_n)$ of norm at most $R$, for some fixed $R\geq1$.
This is possible since the lists from every fixed stage are carried
forward. Let $\xi_n$ be the resulting sum over $\cA$ at stage $n$ and
put $L_n=L_{\xi_n}$. Applying $j_n$ to the entries and forming the
tensor products over $\cN$ gives a sum $\widehat\xi_n$ converging
to $\xi$ in $L^2$ by continuity on bounded sets.

Since $j_n(\cA)$ need not lie in $\cN$, we compare the two inner
products using \eqref{eq:expect}. For a pair of elementary tensors
let $a_0=\widehat a_0=1$ and
\[
 a_i=\bE_{\cA}(y_i^*a_{i-1}b_i),\qquad
 \widehat a_i=\bE_{\cN}
 \big(j_n(y_i)^*\widehat a_{i-1}j_n(b_i)\big).
\]
For fixed $k$ and large $n$ all the subexpressions at stage $n$
belong to $C_n$. Writing $\eta_n=\sum_{m\geq n}\varepsilon_m$,
we obtain
\[
\begin{aligned}
 \|\widehat a_i-j_n(a_i)\|_2
 &\leq R^2\|\widehat a_{i-1}-j_n(a_{i-1})\|_2+\eta_n,\\
 \|\widehat a_k-j_n(a_k)\|_2
 &\leq \eta_n\sum_{i=0}^{k-1}R^{2i}.
\end{aligned}
\]
Taking traces and summing over pairs gives
$\|L_n\|_{\rm HS}=\|\xi_n\|_2\to\|\xi\|_2=\|L\|_{\rm HS}$.

The same estimate holds uniformly after multiplying the first
entry on the left by $u\in\cU(\cP_n)$ and the last on the right
by $u^*$, by the choice of $C_n$. Since $uL_nu^*=L_{u\xi_nu^*}$
and $\xi$ commutes with $j_n(u)\in\cN$, we have
\[
\begin{aligned}
 \|uL_n-L_nu\|_{\rm HS}^2
 &=\|u\xi_nu^*-\xi_n\|_2^2\\
 &\leq\|j_n(u)\widehat\xi_n j_n(u)^*-\widehat\xi_n\|_2^2
       +4r^2\eta_n\sum_{i=0}^{k-1}R^{2i}\\
 &\leq 4\|\widehat\xi_n-\xi\|_2^2
       +4r^2\eta_n\sum_{i=0}^{k-1}R^{2i}\longrightarrow0 .
\end{aligned}
\]
Here the difference of the two tensor sums has at most $2r$ terms.
Averaging over $\cU(\cP_n)$ and using the choice of $\cP_n$ now
gives $\|L_n-S_n\|_{\rm HS}\to0$, where $S_n$ is the projection
of $L_n$ onto $\cF_k(\cA,\cB)$.

Let $F$ and $G$ be the ultralimits of $S_n$ and $S_{n+1}$ along
the same ultrafilter. These limits exist in the finite-dimensional
space $\cF_k(\cA,\cB)$. Comparing mixed inner products as above
gives, for any finite family of maps and their approximations,
\[
 \lim_n\left\|\sum_j\lambda_j S_n^{(j)}\right\|_{\rm HS}
 =\left\|\sum_j\lambda_j L^{(j)}\right\|_{\rm HS}.
\]
In particular all linear relations are preserved, so $L\mapsto F$
is independent of the approximations and is a linear isometry.

The entries defining $L_{n+1}$ differ by $o(1)$ in $L^2$ from
the $\psi_n$-images of those defining $L_n$, since both approximate
the same entries in $\cM$. Thus for each basis tuple $W$ the tests
on nested expectations give
\[
 \|\psi_n(L_n(W))-L_{n+1}(\psi_n W)\|_2\longrightarrow0 .
\]
By \eqref{eq:norm} we may replace $L_n,L_{n+1}$ by $S_n,S_{n+1}$.
Applying \eqref{eq:test} and taking the ultralimit gives
\eqref{eq:passage} on these tuples. Both sides are balanced over
$\cA$ and right $\cA$-linear since $\Psi$ fixes $\cA$, so the right
basis expansion finishes the proof.
\end{proof}

When the ambient algebra is a factor, we can instead mix the
relative commutant in a single step. We will use the following
criterion in Section~\ref{sec:roots}.

\begin{corollary}\label{cor:mixing}
Let $\cA\subset\cB$ be a finite index inclusion of hyperfinite
$\II$ factors and put $\cD=\cA'\cap\cB$. Suppose a unital normal
embedding $\Psi\colon\cB\to\cB^\omega$ fixes $\cA$ pointwise and satisfies
\[
 \bE_{\cA^\omega}\Psi=\bE_{\cA},\qquad
 \bE_{\cD}\Psi(x)=\tau(x)1\quad(x\in\cB),
\]
where $\cD$ is taken in the constant copy. Then
$[\cB:\cA]\in\cC(\cR)$.
\end{corollary}

\begin{proof}
In the proof of Theorem~\ref{thm:limit}, start the lifting argument
with $\id_{\cB}$ and replace $Z(\cB)$ by $\cD$ in \eqref{eq:matrix}.
Since $\cD$ is finite dimensional, we can choose the same coordinate
in the lifting argument to satisfy
\[
 \|\bE_{\cD}\psi_n(b)-\tau(b)1\|_2<\varepsilon_n\qquad(b\in K_n).
\]
For a fixed element $b$ on a dense list in copy $r$, its successive
images satisfy $b_n\in K_n$ for all large $n$. Applying
\eqref{eq:matrix} at stage $n+1$ to $b_{n+1}=\psi_n(b_n)$ gives
\[
\begin{aligned}
 \|\bE_{\cN'\cap\cM}(j_r(b))-\tau(b)1\|_2
 &\leq\|\bE_{\cP_{n+1}'\cap\cB}(b_{n+1})-\tau(b)1\|_2\\
 &\leq\varepsilon_{n+1}+\|\bE_{\cD}\psi_n(b_n)-\tau(b)1\|_2\\
 &<\varepsilon_{n+1}+\varepsilon_n .
\end{aligned}
\]
Thus the limit inclusion is irreducible. The index comparison following
\eqref{eq:expect} gives $[\cM:\cN]=[\cB:\cA]$.
\end{proof}

\subsection{Permuting projections with the same expectation}

\begin{proof}[Proof of Theorem~\ref{thm:add}]
Given $x_1,\ldots,x_s\in\cC(\cR)$, choose irreducible inclusions
$\cN^{(i)}\subset\cM^{(i)}\simeq\cR$ of indices $x_i$.
The $\cN^{(i)}$ are hyperfinite by \cite{Connes}. Put
$S=\{1,\ldots,s\}$ and let $\cR_0$ be another copy of $\cR$. Take
\[
 \cA=\left(\bar\bigotimes_{i\in S}\cN^{(i)}\right)\bar\otimes \cR_0,
 \qquad
 \cB_i=\cM^{(i)}\bar\otimes\left(\bar\bigotimes_{j\ne i}\cN^{(j)}\right)
                    \bar\otimes \cR_0 ,
\]
keeping the tensor factors in their original order. As in
Section~\ref{sec:passage}, put $\delta^2=\sum_i x_i$ and give
$\cB=\bigoplus_i\cB_i$ the weights $\frac{x_i}{\delta^2}$.

Apply Lemma~\ref{lem:compression} to each $\cN^{(i)}\subset\cM^{(i)}$
and denote the resulting projections and homomorphism by $p_i,q_i,\phi_i$.
We view $\cM^{(i)}$ and $p_i$ in the $i$th summand of $\cB^\omega$.
The $i$th tensor factor of $\cA$ induces an embedding of
$(\cN^{(i)})^\omega$ into $\cA^\omega$. Via this embedding we view
$q_i$ and $\phi_i(\cM^{(i)})$ diagonally in $\cB^\omega$. Put
\[
 Q=\prod_i q_i,\qquad Q_{-j}=\prod_{i\ne j}q_i,\qquad
 P_j=p_jQ_{-j},\qquad \Phi_j(y)=\phi_j(y)Q_{-j}\quad(y\in \cM^{(j)}).
\]
Here $Q\in \cA^\omega$ and $P_j$ is supported on the $j$th
summand. We extend $\Phi_j$ to the whole summand by
\[
 \Phi_j\colon\cB_j\longrightarrow Q\cA^\omega Q,\qquad
 \Phi_j(y\otimes a)=\phi_j(y)Q_{-j}a,
\]
where $y\in\cM^{(j)}$ and $a$ belongs to the tensor product of the
remaining factors, including $\cR_0$, viewed in the constant copy
of $\cA$. This is well defined since the coordinatewise tensor
product of the ultrapowers has product trace. We have
\begin{equation}\label{eq:equal}
 \bE_{\cA^\omega}(P_j)=\frac{Q}{\delta^2},\qquad
 P_j y=P_j\Phi_j(y)=\Phi_j(y)P_j\quad (y\in \cB_j).
\end{equation}
In particular, every $\Phi_j(\cB_j)$ commutes with all the $P_i$.

Let $\sigma=(1\,2\,\ldots\,s)$. For $y\in\cB_j$ put
\[
 \Psi(y)=(1-P_j)y+P_{\sigma(j)}\Phi_j(y)
\]
and extend linearly to $\cB$. The projections $P_j$ are mutually
orthogonal and commute with $\cB$ and with all the ranges of
the $\Phi_i$. Since $\Phi_j(1_{\cB_j})=Q$ and $P_i\leq Q$ for all $i$,
$\Psi$ is a unital $*$-homomorphism. It fixes $\cA$ since
$\Phi_j(a1_{\cB_j})=aQ$ for $a\in\cA$. By \eqref{eq:equal},
\[
 \bE_{\cA^\omega}(P_{\sigma(j)}\Phi_j(y))
 =\frac{1}{\delta^2}\Phi_j(y)=\bE_{\cA^\omega}(P_jy).
\]
Thus $\bE_{\cA^\omega}\Psi=\bE_{\cA}$, so $\Psi$ is a normal
trace-preserving embedding.

In the $i$th summand the normalized trace of $P_i$ is
$\frac{\tau(Q)}{x_i}$ by \eqref{eq:equal}. Each target component
trace restricts on each source factor to a multiple of its normalized
trace. Evaluating on the summand units gives
\[
 \mathbf t^\omega\Psi=T\mathbf t,\qquad
 T_{ij}=\left(1-\frac{\tau(Q)}{x_i}\right)\delta_{ij}
           +\frac{\tau(Q)}{x_i}\delta_{i,\sigma(j)} .
\]
Since $0<\tau(Q)=\prod_i\tau(q_i)\leq 2^{-s}$, every diagonal entry
is positive. The cycle connects all the summands, so $T^{s-1}$ has
strictly positive entries. Theorem~\ref{thm:limit} gives an
irreducible inclusion of index $\sum_i x_i$ in $\cR$. Taking $s=2$
gives additive closure, and the semiring assertion follows from
multiplicative closure and $1\in\cC(\cR)$.
\end{proof}

\section{Temperley--Lieb--Jones realizations}\label{sec:tl}

Fix $s\geq4$ and $x_1,\ldots,x_s\in\cC(\cR)$. We keep the diagonal
inclusion and the projections in \eqref{eq:equal} from the proof of
Theorem~\ref{thm:add} and construct a new embedding $\Psi$.
By imposing a family of quantum permutation symmetries
simultaneously, we bound the dimensions of all the higher relative
commutants of a single limit inclusion by the Catalan numbers.

\subsection{Quantum permutation tests}

Let $u=(u_{ij})_{i,j\in S}$ be a magic unitary, i.e., a matrix
of projections in $M_d(\bC)$ whose rows and columns are partitions
of the identity. For $y\in \cB_j$ define, in $M_d(\cB^\omega)$,
\begin{equation}\label{eq:theta}
 \Theta_u(y)=(1-P_j)y1_d+\sum_{i\in S}P_i u_{ij}\Phi_j(y).
\end{equation}
Extend this map linearly to $\cB$. The row relations give a unital
$*$-homomorphism fixing $\cA$ pointwise. Applying
$\bE_{\cA^\omega}$ entrywise to the sum in \eqref{eq:theta}
gives, by \eqref{eq:equal},
\[
 \delta^{-2}\sum_i u_{ij}\Phi_j(y)
 =\bE_{\cA^\omega}(P_j y)1_d .
\]
Thus $\bE_{\cA^\omega}(\Theta_u(y))=\bE_{\cA}(y)1_d$ and
$\Theta_u$ is a normal trace-preserving embedding.

We also use a second kind of test. Fix $i\in S$
and $2$ disjoint pairs of labels $a_1,a_2$ and $b_1,b_2$,
with $b_1=i$. Allow a magic unitary on the $a$ pair with entries
in $M_d((\cN^{(i)})_\omega\cap\{q_i\}')$, an ordinary matrix-valued
magic unitary on the $b$ pair and the identity elsewhere. Formula
\eqref{eq:theta} still defines a test. Indeed the entries on
the $a$ pair commute with $P_j$ and $\Phi_j(\cB_j)$ for both
labels of that pair, and with $\cA$. Products between different
pairs vanish by the summand supports. The column sums still
give the expectation identity.

Extend $F^\omega$ to matrices by multiplying matrix units in
the order of the arguments. To obtain one embedding that works
for every $k$, consider, for a fixed $k$, the subspace of pairs
$F,G\in\cF_k(\cA,\cB)$ satisfying
\[
 F(y_1,\ldots,y_k)1_d
 =G^\omega(\Theta_u y_1,\ldots,\Theta_u y_k)
 \qquad(y_1,\ldots,y_k\in\cB)
\]
for a given test $u$. By finite dimensionality, finitely many
tests give the same intersection as all tests of both kinds.
Enumerate the tests selected for all $k$, together with all
ordinary permutations, as $(u^{(n)})_{n\geq1}$, repeating if necessary.
For their matrix sizes $d_n$ embed
$\prod_n M_{d_n}(\bC)$ with trace weights $2^{-n}$ into the
$\II$ factor $(\cR_0)_\omega$. This algebra has product
trace with the constant copy of $\cR_0$ and the individual
ultrapowers in the other factors. Thus we can form
\[
                 \Psi=\bigoplus_n\Theta_{u^{(n)}}\colon \cB\to \cB^\omega .
\]
It fixes $\cA$ and $\bE_{\cA^\omega}\Psi=\bE_{\cA}$ by the block formulas.
As in the proof of Theorem~\ref{thm:add}, the component traces
give $\mathbf t^\omega\Psi=T\mathbf t$ for a stochastic matrix $T$.
The identity and transposition blocks have positive trace and
$\tau(Q)>0$, so all entries of $T$ are positive.

Apply Theorem~\ref{thm:limit} to this $\Psi$ to obtain an irreducible
inclusion $\cN\subset\cM\simeq\cR$ of index $\delta^2=\sum_i x_i$.
Fix $k\geq1$. For each $F$ in the image of the injection in
Theorem~\ref{thm:limit}, choose $G$ as in \eqref{eq:passage}.
The matrix units in $(\cR_0)_\omega$ commute with the entries
of the tests, and the expectation is $\cA^\omega$-bimodular.
Thus the iterated expectation formula gives \eqref{eq:passage}
in each matrix block with $\Theta_{u^{(n)}}$ in place of $\Psi$.
The identity block gives $F=G$. By our choice of tests, for
every $u$ of either kind we obtain
\begin{equation}\label{eq:invariance}
        F^\omega(\Theta_u y_1,\ldots,\Theta_u y_k)
                         =F(y_1,\ldots,y_k)1_d\qquad (y_i\in \cB).
\end{equation}

\subsection{A spanning property of quantum permutations}

We recall two facts about quantum permutations
\cite[Theorems~3.2 and~3.6]{BCF}. For $s\geq4$, the invariant
forms of the $k$th tensor power of the fundamental representation
of $S_s^+$ have a basis indexed by the noncrossing partitions of
$\{1,\ldots,k\}$. The entry of the form associated with $\pi$ is
$1$ if the indices are constant on each block of $\pi$, and $0$
otherwise. By self-duality the corresponding matrices on $2k$
indices, with the input indices in reverse order, form a basis
of the intertwining endomorphisms. The polynomial algebra is
residually finite dimensional. Thus these assertions hold when
the intertwining relations are tested on all finite-dimensional
magic unitaries.

We use a change of basis on $2$ pairs of labels to recover the
variables of a multilinear form one at a time. The following
spanning property allows us to restrict the preceding variables
to words encoded by Dyck paths.

\begin{proposition}\label{prop:span}
Let $s\geq4$ and let $(e_j)_{j\in S}$ be the standard basis of
$\bC^s$. Choose $4$ distinct labels $a_1,a_2,b_1,b_2\in S$ and put
\[
 a_\pm=\frac{e_{a_1}\pm e_{a_2}}{\sqrt{2}},\qquad
 b_\pm=\frac{e_{b_1}\pm e_{b_2}}{\sqrt{2}} .
\]
Read a Dyck path in pairs of steps, writing $h$ for half the
height just before the pair. Use the following letters, where
$U$ and $D$ denote an up step and a down step.
\[
\begin{array}{c|cccc}
 &UU&DD&UD&DU\\ \hline
 h\text{ even}&a_-&b_-&a_+&b_+\\
 h\text{ odd}&b_-&a_-&b_+&a_+
\end{array}
\]
For $\ell\geq1$ let $\mathcal W_\ell\subseteq(\bC^s)^{\otimes\ell}$
be the span of the words of length $\ell$ which, read backwards,
are initial segments of such encodings. For a magic unitary
$u=(u_{ij})_{i,j\in S}$ with entries in $M_d(\bC)$, put
\[
 U_\ell(u)_{\mathbf i,\mathbf j}=u_{i_1j_1}\cdots u_{i_\ell j_\ell}
 \qquad(\mathbf i,\mathbf j\in S^\ell).
\]
For $\xi\in(\bC^s)^{\otimes\ell}$ we regard $U_\ell(u)\xi$ as a
column with entries
\[
 [U_\ell(u)\xi]_{\mathbf j}
 =\sum_{\mathbf i\in S^\ell}U_\ell(u)_{\mathbf j,\mathbf i}\xi_{\mathbf i}
 \in M_d(\bC).
\]
Then the vectors
\[
 \big[(\id\otimes f)(U_\ell(u))\big]\xi,\qquad
 \xi\in\mathcal W_\ell,\quad f\in M_d(\bC)^*,
\]
span $(\bC^s)^{\otimes\ell}$ as $d\geq1$ and $u$ vary.
\end{proposition}

\begin{proof}
We first show that on $m$ positions the encodings of complete
Dyck paths separate the invariant forms. For a noncrossing
partition $\pi$, its form on a word in $a_\pm,b_\pm$ is
$2^{|\pi|-\frac{m}{2}}$ if on each block the letter $a$ or $b$ is
constant and the number of minus signs is even. Otherwise it
is $0$. This follows by summing both coordinates on each
block independently.

Write $c_j=0,1$ for $a,b$ and $\epsilon_j=0,1$ for $+,-$,
respectively. At position $j$ put $2$ bits
\[
       L_j=c_j+\sum_{t<j}\epsilon_t,\qquad
       R_j=L_j+\epsilon_j\pmod 2.
\]
The block condition is equivalent to $R_j=L_{j'}$ for every
cyclic successor $j'$ of $j$ in its block. Indeed the gaps
between successive members consist of whole blocks. Conversely
summing the equalities around a block gives even parity, and
using the gaps then gives constant color. Joining the right point
of $j$ to the left point of $j'$ gives a noncrossing pairing
of $2m$ points. This correspondence is bijective since one
recovers the successors and both sets have Catalan cardinality.

For an encoded path the parity of $h$ is the parity of the
preceding minus signs. Hence a $0$ on the left denotes an up
step and a $0$ on the right a down step. A nonzero evaluation
therefore pairs opposite steps. At each cut the height is at
most the number of pairs crossing the cut. Equality at every cut
gives the unique noncrossing pairing obtained by matching each
down step with the last unmatched up step. Ordering by the sum of
the heights gives a triangular matrix with nonzero diagonal.
We may start at any cyclic cut, since cyclic permutations preserve
noncrossing partitions.

Let $K$ be the span in the statement. It contains $\mathcal W_\ell$ by the
identity permutation. Products of slices are slices for the magic
unitary $(\sum_t u_{it}\otimes v_{tj})_{ij}$. Hence
$K\otimes\bC^d$ is invariant under each $U_\ell(u)$ with entries
in $M_d(\bC)$. In finite dimension this unitary also preserves
the orthogonal complement. The projection onto $K^\perp$ is
therefore an intertwiner. Regard its matrix as an invariant
form on $2\ell$ positions with the input indices in reverse order.
It vanishes on all complete encodings starting at the first
reversed input, since the input belongs to $\mathcal W_\ell$ and the output
is unrestricted. The first part of the proof gives $K^\perp=0$.
\end{proof}

\subsection{Recovering a form from its values on the projections}

Let $F$ satisfy \eqref{eq:invariance}. For each $j\in S$ fix a right
basis $(v_{jt})_t$ of $\cM^{(j)}$ over $\cN^{(j)}$. In the $j$th
summand we have
\[
 \sum_t v_{jt}v_{jt}^*=x_j1_{\cB_j},\qquad
 P_j=\frac{1}{x_j}\sum_t\Phi_j(v_{jt})v_{jt}^* .
\]
The first identity follows by applying the dual expectation to
the basis identity in the basic construction. The second is the
left basis expansion used in Lemma~\ref{lem:twist}.

First take a magic unitary $u$ with complex matrix entries.
Substitution in \eqref{eq:theta} gives
\[
 P_j(u):=\frac{1}{x_j}\sum_t\Phi_j(v_{jt})\Theta_u(v_{jt}^*)
                 =\sum_{i\in S}P_i u_{ij}.
\]
Indeed the unchanged part contributes $(1-P_j)P_j=0$.
We call a tuple \emph{constant} if all its entries belong to the
constant copy of $\cB$ in $\cB^\omega$. For such a tuple
$c=(c_1,\ldots,c_m)$, write
$\Theta_u c=(\Theta_u(c_1),\ldots,\Theta_u(c_m))$, omitting the
tuple when $m=0$. For $1\leq\ell\leq k$ and $c\in\cB^{k-\ell}$ we obtain
\begin{equation}\label{eq:move}
 F^\omega(P_{j_1}(u),\ldots,P_{j_\ell}(u),\Theta_u c)
       =F^\omega(P_{j_1},\ldots,P_{j_\ell},c)1_d .
\end{equation}
Expand the $\ell$th entry first. Its left coefficient passes through
the preceding $P_j(u)$ by \eqref{eq:equal} and balancing over
$\cA^\omega$. Repeat from right to left on both sides. The products
of coefficients agree in the same order, and the remaining
values agree by \eqref{eq:invariance}.

For $\ell=k$, define $g\colon S^k\to\bC$ by
\begin{equation}\label{eq:array}
        F^\omega(P_{j_1},\ldots,P_{j_k})
                     =g(j_1,\ldots,j_k)Q .
\end{equation}
Indeed the expansion just given puts the value in the factor
\[
 \left(\bar\bigotimes_i\phi_i(\cM^{(i)})\right)
             \bar\otimes \cR_0
\]
with unit $Q$. Since each $P_j$ commutes with $\cA$, so does
the left-hand side of \eqref{eq:array}.
Irreducibility of the $\cN^{(i)}\subset\cM^{(i)}$ gives \eqref{eq:array}.
By \eqref{eq:move},
\[
  \sum_{\mathbf i\in S^k}g(i_1,\ldots,i_k)
      u_{i_1j_1}\cdots u_{i_kj_k}=g(j_1,\ldots,j_k)1_d .
\]
Thus $g$ is an invariant form for $S_s^+$.

\begin{proof}[Proof of Theorem~\ref{thm:tl}]
We show that the map $F\mapsto g$ in \eqref{eq:array} is injective.
Suppose $g=0$. We prove by descending induction that
\begin{equation}\label{eq:induction}
 F^\omega(P_{j_1},\ldots,P_{j_r},c)=0
 \quad(j_1,\ldots,j_r\in S,\ c\in(\cB^\omega)^{k-r}).
\end{equation}
The case $r=k$ follows from \eqref{eq:array}. Suppose $r\geq1$
and put $\ell=r-1$. To free the $r$th variable in summand $i$,
we first restrict the preceding $\ell$ variables to the words of
Proposition~\ref{prop:span}. The height of the path tells us where
to insert the unitary of Lemma~\ref{lem:twist}. Once that lemma
has recovered the $r$th variable, Proposition~\ref{prop:span} removes
the restriction on the preceding ones.

For $\alpha\in\bC^s$ with coordinates $\alpha(j)$ put
\[
 P_\alpha=\sum_{j\in S}\alpha(j)P_j,\qquad
 P_\alpha(u)=\sum_{j\in S}\alpha(j)P_j(u).
\]
Choose the pairs in Proposition~\ref{prop:span} with $b_1=i$.

\smallskip
\noindent\emph{The two permutations.}
Use row and column indices $h,\nu\in\{0,\ldots,L\}$, where
$L>\ell+1$. Let $\sigma_a$
interchange $(0,1),(2,3),\ldots$ and $\sigma_b$ interchange
$(1,2),(3,4),\ldots$, fixing all unpaired indices.
Choose $V\in\cU(q_i(\cN^{(i)})_\omega q_i)$ and put
$W_0=V+1-q_i$ and $W_h=1$ for $h>0$. Define self-adjoint unitaries by
\[
       C^a_{h\nu}=\delta_{\nu,\sigma_a(h)} W_h^*W_\nu,\qquad
       C^b_{h\nu}=\delta_{\nu,\sigma_b(h)}1 .
\]
On the two pairs, respectively, use
\[
       \frac{1}{2}\begin{pmatrix}1+C&1-C\\1-C&1+C\end{pmatrix},
                    \qquad C=C^a,\ C^b ,
\]
and fix all other labels. These are tests of the
second kind following \eqref{eq:theta}. Write $\Theta$ for the
resulting embedding.

Let $\alpha_1,\ldots,\alpha_\ell$ read backwards be an encoded
prefix. Starting with $h_\ell=0$, let $h_{j-1}$ be the half-height
after reading $\alpha_j$ from height $h_j$. An $a_-$ applies
$\sigma_a$, a $b_-$ applies $\sigma_b$ and a plus sign leaves the
index unchanged. In particular both indices at a $b$ letter are
positive. The permutations are involutions, so the same rule
takes $h_{j-1}$ to $h_j$ in the forward direction.

For $\alpha=\alpha_j$, $h=h_{j-1}$ and $h'=h_j$ we have
\begin{equation}\label{eq:row-twist}
 \sum_{b,t}\frac{\alpha(b)}{x_b}\Phi_b(v_{bt}) W_h
               [\Theta(v_{bt}^*)]_{h\nu}
       =\delta_{\nu,h'}P_\alpha W_{h'} .
\end{equation}
On an $a$ letter, $W_h$ commutes with the two compressions and
their coefficients. The sum and difference of the two columns
act by $1$ and $C^a$, respectively, and $W_h C^a_{hh'}=W_{h'}$
for the minus sign. On a $b$ letter both $W$'s are $1$, so the
same computation uses $C^b$. At position $r$ the $i$th label is
fixed in row $0$. Consequently
\begin{equation}\label{eq:row-last}
 \frac{1}{x_i}\sum_t\Phi_i(v_{it})W_0[\Theta(v_{it}^*)]_{0\nu}
       =\delta_{0\nu}Q_{-i}Z_i(V),
\end{equation}
where $Z_i(V)$ is given by Lemma~\ref{lem:twist} in the $i$th
factor. In particular $V$ stays to the right of $\Phi_i(v_{it})$.

\smallskip
\noindent\emph{Removing the last projection.}
For a constant tail $c$ of length $k-r$, the induction hypothesis
gives
\[
      F^\omega(P_{\alpha_1},\ldots,P_{\alpha_\ell},P_i,c)W_{h_0}=0 .
\]
Expand the first $r$ entries by the left basis formula, starting
at $r$. In each term $W_{h_0}$ commutes with the value of $F$ on
constant inputs, which belongs to $\cA$. Move it just to the left
of that value, keeping all the $\Phi$-coefficients to its left.
More explicitly, set $\alpha_r=e_i$. For $j=1,\ldots,r$, choose
the pairs $(i_j,t_j)$ independently, where $i_j\in S$ and $t_j$
indexes the chosen basis of $\cM^{(i_j)}$ over $\cN^{(i_j)}$. Put
\[
 D_j=\frac{\alpha_j(i_j)}{x_{i_j}}\Phi_{i_j}(v_{i_j t_j}),
 \qquad y_j=v_{i_j t_j}^* .
\]
Only $i_r=i$ contributes. Applying \eqref{eq:invariance} in row $h_0$
gives
\[
 \sum_{(i_1,t_1),\ldots,(i_r,t_r)}
 D_r\cdots D_1 W_{h_0}
 [F^\omega(\Theta y_1,\ldots,\Theta y_r,\Theta c)]_{h_0\nu}=0 .
\]
For example, take $r=2$ and $\alpha_1=a_-$, so $h_0=1$, $h_1=0$
and $C^a_{10}=W_0$. Summing over $(i_1,t_1)$ by
\eqref{eq:row-twist} leaves only column $0$. For each $(i_2,t_2)$
the resulting term is
\[
\begin{aligned}
 &D_2\big[F^\omega(P_{a_-}W_0,\Theta y_2,\Theta c)\big]_{0\nu}\\
 &\qquad=\big[F^\omega(P_{a_-},D_2W_0\Theta y_2,\Theta c)\big]_{0\nu}.
\end{aligned}
\]
Indeed $D_2$ commutes with $P_{a_-}$ by \eqref{eq:equal}, and we
balance $W_0$ into the second argument. Thus $D_2$ stays to the
left of $W_0$, as required in \eqref{eq:row-last}.

In general, summing over $(i_j,t_j)$ for $j=1,\ldots,\ell$ in
order leaves only column $h_j$ at step $j$ by \eqref{eq:row-twist}.
Move $D_{j+1}$ past the preceding $P_{\alpha_1},\ldots,P_{\alpha_j}$
and balance $W_{h_j}$ into the next argument. Applying
\eqref{eq:row-last} at the last step gives
\[
 F^\omega(P_{\alpha_1},\ldots,P_{\alpha_\ell},Q_{-i}Z_i(V),
                       \Theta c)_{0\nu}=0\qquad(0\leq\nu\leq L).
\]
For $\ell=0$ only \eqref{eq:row-last} is used.

For a nonempty tail we may now replace the transformed entries
by arbitrary matrix arguments. Indeed, the elementary tensors of
the diagonal images of a constant right basis form a right basis
over $M_{L+1}(\cA^\omega)$. Replacing each $b1_{L+1}$ in these
tensors by $\Theta(b)$ preserves their Gram matrix, by successive
applications of the expectation identity and $\Theta(a)=a1_{L+1}$
for $a\in\cA$.

Let $S_0$ and $S_1$ send a column of right coefficients to the
corresponding linear combination of the original and transformed
tensors, respectively. The basis property and equality of Gram
matrices give
\[
 S_0S_0^*=1,\qquad S_1^*S_1=S_0^*S_0 .
\]
Thus $S_1$ is a partial isometry. With the unnormalized module
traces on the respective endomorphism algebras,
\[
 \operatorname{Tr}(S_1S_1^*)=\operatorname{Tr}(S_1^*S_1)
 =\operatorname{Tr}(S_0^*S_0)=\operatorname{Tr}(1).
\]
Faithfulness gives $S_1S_1^*=1$, so the transformed family is
again a right basis. Since right multiplication preserves the
vanishing of a whole output row, we may take diagonal tail
entries $c_j1_{L+1}$ with $c_j\in\cB^\omega$. This gives, also
for the empty tail,
\[
 F^\omega(P_{\alpha_1},\ldots,P_{\alpha_\ell},Q_{-i}Z_i(V),c)=0
                  \qquad(c\in(\cB^\omega)^{k-r}).
\]
By balancing, this holds on the right $(\cN^{(i)})^\omega$-span of the
$Z_i(V)$. With the other entries fixed the form is $L^2$-continuous
in this slot by the iterated expectation formula. Lemma~\ref{lem:twist}
therefore gives the same equality with $Qy$ in place of
$Q_{-i}Z_i(V)$ for every $y\in\cM^{(i)}$. If $\ell=0$ and $c$ is constant
this says $QF(y,c)=0$, whence $F(y,c)=0$ since $Q$ has positive
trace and commutes with the factor $\cA$.

\smallskip
\noindent\emph{Removing the prefix restriction.}
Suppose $\ell>0$. We can drop $Q$ in $Qy$ by balancing against
$P_{\alpha_\ell}$. For a constant tail, apply \eqref{eq:move} to
the resulting identity with any magic unitary $u$ with entries
in $M_d(\bC)$. This gives
\[
       F^\omega(P_{\alpha_1}(u),\ldots,P_{\alpha_\ell}(u),
                                     \Theta_u y,\Theta_u c)=0 .
\]
As above we may use any tail after $\Theta_u y$. Furthermore
\[
       \Theta_u y-y1_d=\sum_b P_b(u_{bi}-\delta_{bi}1_d)\Phi_i(y).
\]
Each of these terms gives $0$ by \eqref{eq:induction} after
balancing its right coefficient into the tail or the output.
Taking a constant tail and expanding the first $\ell$ positions
now gives
\[
 \sum_{\mathbf j\in S^\ell}
 F^\omega(P_{j_1},\ldots,P_{j_\ell},y,c)\otimes
       \big[U_\ell(u)(\alpha_1\otimes\cdots\otimes\alpha_\ell)\big]_{\mathbf j}=0 .
\]
Apply matrix functionals and Proposition~\ref{prop:span}. Every
coefficient vanishes. Vary $i$ and use the right basis expansion
of $\cB_i$ over $\cA$. A constant right basis in the last $k-\ell$
positions gives \eqref{eq:induction} with $r$ replaced by $\ell$.
This proves $F=0$.

By Theorem~\ref{thm:limit} and the noncrossing partition basis,
\[
 \dim(\cN'\cap \cM_{k-1})\leq\frac{1}{k+1}\binom{2k}{k}.
\]
Since $\delta^2\geq4$, the Temperley--Lieb--Jones subspace already has
this dimension \cite{JonesPA,JMS}. Equality holds for every
$k$ for the same inclusion. This proves the theorem.
\end{proof}

\begin{remark}
Suppose $\delta^2\geq4$. For each $k$, assume that the scalar
array $g$ in \eqref{eq:array} determines every $F$ in the image
of the embedding in Theorem~\ref{thm:limit}. Since the relative
commutant contains the Temperley--Lieb--Jones subspace and $g$
has only $s^k$ entries, we have
\[
 \frac{1}{k+1}\binom{2k}{k}
 \leq \dim(\cN'\cap\cM_{k-1})\leq s^k .
\]
Taking $k$th roots and letting $k\to\infty$ gives
\[
 4=\lim_{k\to\infty}\sqrt[k]{\frac{1}{k+1}\binom{2k}{k}}\leq s .
\]
Thus recovering $F$ from $g$ in every degree requires at least
$4$ summands. This does not preclude other $A_\infty$ realizations
with fewer summands.
\end{remark}

\section{Adding square roots of indices}\label{sec:roots}

We first relate extremal indices to sums of square roots of
irreducible indices. We then show how to preserve the index of
an extremal inclusion while making the limit inclusion irreducible.

\subsection{Extremal indices and corner indices}

Let $\cA\subset\cB$ be an inclusion of hyperfinite $\II$ factors of
finite index $\delta^2$. For a partition of $1$ by minimal projections
$p_1,\ldots,p_r$ in $\cA'\cap \cB$, put $w_i=\tau(p_i)$ and
$x_i=[p_i\cB p_i:\cA p_i]$. By the local index formula of Jones
\cite{Jones}, see also \cite[formulas~(0.13)--(0.14)]{PP} and
\cite[Section~2.2]{Popa}, we have
\begin{equation}\label{eq:roots-corners}
 \delta^2=\sum_i\frac{x_i}{w_i}
       \geq\left(\sum_i\sqrt{x_i}\right)^2 .
\end{equation}
Indeed, the left dimension of $p_iL^2(\cB)$ over $p_i\cB p_i$ is
$\frac{1}{w_i}$, and restriction to $\cA p_i$ multiplies it by $x_i$.
Thus finiteness of the corner indices already implies finiteness
of the index. The normalized left $\cA$-module trace of $p_i$ is
$\frac{x_i}{\delta^2 w_i}$, whereas $\tau(p_i)=w_i$. Hence equality
in \eqref{eq:roots-corners} holds precisely when $x_i=\delta^2 w_i^2$
for all $i$, or equivalently, when $\cA\subset \cB$ is extremal.

It follows that
\[
 \sqrt{\cE(\cR)}
 =\left\{\sum_{i=1}^r\sqrt{x_i}\,\middle|\,
          r\geq1,\ x_1,\ldots,x_r\in\cC(\cR)\right\}.
\]
Indeed, each corner inclusion is irreducible since
\[
 (\cA p_i)'\cap p_i\cB p_i=p_i(\cA'\cap\cB)p_i=\bC p_i .
\]
Thus the equality case of \eqref{eq:roots-corners} gives one
inclusion. Conversely, given $x_1,\ldots,x_r\in\cC(\cR)$, put
\[
 \delta=\sum_{i=1}^r\sqrt{x_i},\qquad
 w_i=\frac{\sqrt{x_i}}{\delta}.
\]
Choose a partition of $1$ by projections $p_i\in\cR$ with
$\tau(p_i)=w_i$. Since the corners and their finite index
subfactors are isomorphic to $\cR$, there are unital embeddings
$\rho_i\colon\cR\to p_i\cR p_i$ with irreducible images of index
$x_i$. For $\rho=\sum_i\rho_i$, the $p_i$ are minimal in
$\rho(\cR)'\cap\cR$. By \eqref{eq:roots-corners},
\[
 [\cR:\rho(\cR)]=\sum_i\frac{x_i}{w_i}=\delta^2 .
\]
Since $x_i=\delta^2 w_i^2$, this inclusion is extremal.

Consequently $\cE(\cR)=\cC(\cR)$ if and only if
$\sqrt{\cC(\cR)}$ is closed under addition. To prove the equality
we will apply Corollary~\ref{cor:mixing} to a modification of
an extremal inclusion. Small unitary conjugations will contract
the nonscalar part of the relative commutant while controlling
the increase in the squared $L^2$-norm of the expectation.

\subsection{An isometry from extremality}

Suppose $\cA\subset\cB$ is extremal. Put
\[
 \cD=\cA'\cap\cB,\qquad \cQ=\cA'\cap\cB^\omega .
\]

\begin{lemma}\label{lem:roots-isometry}
There is a unique linear map $\Gamma\colon \cQ\longrightarrow \cQ$ such that
\begin{equation}\label{eq:roots-turn}
 \bE_{\cA^\omega}(x\Gamma(h))=\bE_{\cA^\omega}(hx)\qquad (x\in \cB,\ h\in \cQ).
\end{equation}
It is a $\cD$-bimodular $L^2$-isometry onto $\cQ$ with
$\Gamma^{-1}(h)=\Gamma(h^*)^*$.
\end{lemma}

\begin{proof}
Let $e=e_{\cA}$ and $\cB_1=\langle \cB,e\rangle$ with normalized trace
$\tau_1$. Take a finite Pimsner--Popa basis \cite[Proposition~1.3]{PP}
so that
\[
 \sum_j v_j e v_j^*=1,\qquad
 x=\sum_j v_j \bE_{\cA}(v_j^*x)=\sum_j \bE_{\cA}(xv_j)v_j^* .
\]
The second expansion and $[h,\cA]=0$ give \eqref{eq:roots-turn} for
\[
 \Gamma(h)=\sum_j v_j \bE_{\cA^\omega}(hv_j^*).
\]
Taking $x=v_j^*$ and using the first expansion coordinatewise
gives uniqueness in $\cB^\omega$. For $a\in \cA$,
\[
 \bE_{\cA^\omega}(xa\Gamma(h))=\bE_{\cA^\omega}(hxa)=\bE_{\cA^\omega}(x\Gamma(h)a).
\]
Hence $\Gamma(h)\in \cQ$. For $b\in \cD$ and $y\in \cB^\omega$ we have
$\bE_{\cA^\omega}(by)=\bE_{\cA^\omega}(yb)$ by pairing with $\cA^\omega$.
Moving the two coefficients of $bhc$ in this way gives
$\Gamma(bhc)=b\Gamma(h)c$ for $b,c\in \cD$.
Taking adjoints in \eqref{eq:roots-turn} gives
\[
 \bE_{\cA^\omega}(x h^*)=\bE_{\cA^\omega}(\Gamma(h)^*x)
 \qquad (x\in\cB).
\]
Uniqueness gives $\Gamma(\Gamma(h)^*)=h^*$. Thus the map
$h\mapsto\Gamma(h^*)^*$ is both a left and a right inverse of $\Gamma$.

Put $z=\bE_{\cB_1}(h^*eh)\in \cA'\cap \cB_1$, taking expectation onto
the constant copy. For $b\in \cB$, compression by $e$ gives
\[
 \|\bE_{\cA^\omega}(hb)\|_2^2=\delta^2\tau_1(zbeb^*)
                     =\langle z\widehat b,\widehat b\rangle .
\]
Let $J\widehat b=\widehat{b^*}$. Since $J\cB_1J=\cA'$, the two
normalized module traces on the positive element $z$ are
$\tau_1(z)$ and $\tau_1(JzJ)$. They agree by extremality
\cite[Remark~2.3.2]{Burns}. Thus the basis identities give
\begin{align*}
 \|\Gamma(h)\|_2^2
 &=\sum_j\|\bE_{\cA^\omega}(hv_j^*)\|_2^2
   =\sum_j\langle JzJ\widehat{v_j},\widehat{v_j}\rangle\\
 &=\delta^2\tau_1(JzJ)=\delta^2\tau_1(z)=\|h\|_2^2 .\qedhere
\end{align*}
\end{proof}

\subsection{Orthogonal translates}

We want to sum \eqref{eq:roots-turn} along an orbit of $\Gamma$.
To control the norm of the sum, we arrange that the translates
are orthogonal by tensoring with a copy of $\cR$.

Let $\cS=\bar\bigotimes_{n\geq2}M_2(\bC)^{\otimes n}$. In the $n$th
block let $u_n$ implement the cyclic permutation of the $n$
factors and let $z_n$ be a self-adjoint unitary of trace $0$ in the
first factor. Put $\alpha=\bigotimes_{n\geq2}\Ad u_n$.
We use the same notation for automorphisms of $\cS$ and their
coordinatewise extensions to $\cS^\omega$.
Every nonzero power $\alpha^k$ is outer. Indeed $(z_n)$ is a central
sequence and $\|\alpha^k(z_n)-z_n\|_2=\sqrt{2}$ for $n>|k|$.

With the projections in \eqref{eq:roots-corners}, put
\[
 \widetilde{\cB}=\cB\bar\otimes \cS,\qquad
 \iota(a\otimes b)=\sum_i ap_i\otimes\alpha^i(b),\qquad
 \widetilde{\cA}=\iota(\cA\bar\otimes \cS).
\]
We write $p_i$ also for $p_i\otimes1$. Then
\[
 \widetilde{\cA}'\cap\widetilde{\cB}=\bigoplus_i\bC p_i .
\]
Indeed, commutation with $\cA\otimes1$ leaves $\cD\bar\otimes \cS$.
A nonzero off-diagonal coefficient commuting with $\iota(1\otimes \cS)$
would yield a nonzero intertwiner between two distinct powers of
$\alpha$, making their quotient inner. Each diagonal corner is
scalar since $p_i\cD p_i=\bC p_i$ and $\cS$ is a factor.
The corner inclusions are the original ones tensored with $\cS$,
so \eqref{eq:roots-corners} gives $[\widetilde{\cB}:\widetilde{\cA}]=\delta^2$.
By trace duality, the conditional expectation is given by
\begin{equation}\label{eq:roots-twist}
 \bE_{\widetilde{\cA}}(x\otimes b)
 =\iota\left(\sum_i \bE_{\cA}(xp_i)\otimes\alpha^{-i}(b)\right).
\end{equation}

\begin{lemma}\label{lem:roots-direction}
For every $\varepsilon>0$ there exists a self-adjoint
$h\in\widetilde{\cA}'\cap\widetilde{\cB}^\omega$ such that
\[
 \|p_i h p_j\|_2=1\quad(i\ne j),\qquad
 \|\bE_{\widetilde{\cA}^\omega}([h,x])\|_2\leq\varepsilon\|x\|
       \quad(x\in\widetilde{\cB}).
\]
\end{lemma}

\begin{proof}
Fix $i<j$. Take $a\in p_i \cQ p_j$ with $\|a\|_2=1$.
Indeed, for each full matrix algebra $\cP$ in an increasing exhaustion
of $\cA$, the factor $\cP'\cap \cB$ contains partial isometries between
subprojections of $p_i,p_j$ of trace $\min(w_i,w_j)$. Normalizing
in $L^2$ and passing to the ultrapower gives $a$.

Set $\beta=\alpha^{j-i}$, $U_n=u_2\cdots u_{n-1}$, and
$v=(U_n^{i-j}z_n)_\omega\in \cS^\omega$. Then
$v\beta(b)=bv$ for $b\in \cS$, as one sees first on finite tensors.
The translates $\beta^m(v)$, $m\geq0$, are orthonormal in $L^2$.
Indeed $\beta$ fixes $U_n$, and two distinct translates of $z_n$
occupy different factors for all sufficiently large $n$.
Taking tensor products coordinatewise, put
\[
 h_m=\Gamma^m(a)\otimes\beta^m(v)\qquad(m\geq0).
\]
By Lemma~\ref{lem:roots-isometry} these are orthonormal and belong
to $p_i(\widetilde{\cA}'\cap\widetilde{\cB}^\omega)p_j$.
We have
\begin{equation}\label{eq:roots-shift}
 \bE_{\widetilde{\cA}^\omega}(h_m x)=\bE_{\widetilde{\cA}^\omega}(xh_{m+1})
                   \qquad(x\in\widetilde{\cB}).
\end{equation}
It suffices to take $x=y\otimes b$ with $y\in p_j\cB p_i$, since
all other corners give $0$ on both sides. In the coordinates of
$\iota$ in \eqref{eq:roots-twist}, the first tensor factors agree
by \eqref{eq:roots-turn}. For $w=\beta^m(v)$ the relation
$w\beta(c)=cw$ with $c=\beta^{-1}(b)$ gives $wb=\beta^{-1}(b)w$.
Hence the second factors agree as well, since
\[
 \alpha^{-i}(wb)=\alpha^{-i}(\beta^{-1}(b)w)
                =\alpha^{-j}(b\beta(w)).
\]
This proves \eqref{eq:roots-shift} by $L^2$-density.

Put $k_{ij}=\frac{1}{\sqrt{L}}\sum_{m=0}^{L-1}h_m$. Then $\|k_{ij}\|_2=1$
and telescoping gives
\[
 \|\bE_{\widetilde{\cA}^\omega}([k_{ij},x])\|_2
 =\frac{1}{\sqrt{L}}\|\bE_{\widetilde{\cA}^\omega}(x(h_L-h_0))\|_2
 \leq\sqrt{\frac{2}{L}}\,\|x\|.
\]
The same estimate holds for $k_{ij}^*$. Take
$h=\sum_{i<j}(k_{ij}+k_{ij}^*)$ with $r(r-1)\sqrt{\frac{2}{L}}\leq\varepsilon$.
\end{proof}

\subsection{Small unitary conjugations}

We now write $\cA\subset\cB$ for the inclusion
$\widetilde{\cA}\subset\widetilde{\cB}$ and put
$\cD=\cA'\cap\cB=\bigoplus_i\bC p_i$.
On $\cB^\omega$, $\bE_{\cD}$ denotes the conditional expectation
onto the constant copy of $\cD$.

\begin{lemma}\label{lem:roots-step}
For each $0<\varepsilon<1$ and all sufficiently small $t>0$, there
exists a unitary $u\in \cA'\cap \cB^\omega$ such that for all
$x\in \cB$ with $\|x\|\leq1$,
\begin{align}
 0\leq \|\bE_{\cA^\omega}(uxu^*)\|_2^2-\|\bE_{\cA}(x)\|_2^2
     &\leq 4\varepsilon^2 t^2,\label{eq:roots-cost}\\
 \|\bE_{\cD}(uxu^*)-\tau(x)1\|_2
     &\leq\left(1-\frac{t^2}{4}\right)\|\bE_{\cD}(x)-\tau(x)1\|_2 .\label{eq:roots-mix}
\end{align}
\end{lemma}

\begin{proof}
Take $h$ from Lemma~\ref{lem:roots-direction} and $u=\exp(ith)$.
As $u$ commutes with $\cA$, the projection of $\bE_{\cA^\omega}(uxu^*)$
onto $L^2(\cA)$ is $\bE_{\cA}(x)$. Thus the difference in
\eqref{eq:roots-cost} equals $\|\bE_{\cA^\omega}(uxu^*)-\bE_{\cA}(x)\|_2^2$.
By Taylor's formula,
\[
 \|\bE_{\cA^\omega}(uxu^*)-\bE_{\cA}(x)\|_2
 \leq t\|\bE_{\cA^\omega}([h,x])\|_2+2t^2\|h\|^2
 \leq \varepsilon t+2t^2\|h\|^2 .
\]
Take $2t\|h\|^2\leq\varepsilon$.

Since $u$ commutes with $\cA$, the map $x\mapsto\bE_{\cD}(uxu^*)$
is constant on the $\cU(\cA)$-conjugacy orbit of $x$. The
$L^2$-closed convex hull of this orbit contains $\bE_{\cD}(x)$, so
\[
 \bE_{\cD}(uxu^*)=\bE_{\cD}(u\bE_{\cD}(x)u^*).
\]
On $\cD$ the map $y\mapsto \bE_{\cD}(uyu^*)$ has stochastic matrix
\[
 P_{ij}=\frac{\|p_iup_j\|_2^2}{w_i}
\]
with invariant probability vector $\mathbf w=(w_i)_{i=1}^r$. For $i\ne j$,
$\|p_iup_j\|_2\geq t-\frac{t^2\|h\|^2}{2}\geq\frac{t}{2}$.
Since $P_{ii}\to1$ as $t\to0$, all entries satisfy
$P_{ij}\geq \frac{t^2}{4}w_j$ for small $t$. Subtracting the matrix
with entries $\frac{t^2}{4}w_j$ and dividing by $1-\frac{t^2}{4}$ gives
another stochastic matrix preserving $\mathbf w$. It is contractive
on $\ell^2(\mathbf w)$, proving \eqref{eq:roots-mix}.
\end{proof}

\subsection{Passing to the limit}

\begin{proof}[Proof of Theorem~\ref{thm:roots}]
We apply Corollary~\ref{cor:mixing} to the twisted inclusion
$\cA\subset\cB$ above, whose index is still $\delta^2$.
Fix an integer $L\geq2$, put $\varepsilon=\frac{1}{L}$ and take $0<t\leq1$
as in Lemma~\ref{lem:roots-step}. Put $m=\left\lceil\frac{L}{t^2}\right\rceil$.

Let $\cP\subset \cA$ be a full matrix algebra and $K$ a finite
subset of the unit ball of $\cB$. A unitary in $\cP'\cap \cB$ realizes
both upper bounds of Lemma~\ref{lem:roots-step} on $K$, each
up to an additive error $\frac{1}{Lm}$. Indeed the unitary in that
lemma lifts to unitaries in $\cP'\cap \cB$ by averaging over $\cU(\cP)$
and completing polar decompositions. Since $\cD$ is finite
dimensional, one coordinate suffices for $K$. Repeat this $m$
times, updating $K$ by each conjugation. The product
$V_L\in \cP'\cap \cB$ of the unitaries satisfies, for $x$ in the
original $K$,
\[
 \begin{aligned}
 \|\bE_{\cA}(V_LxV_L^*)\|_2^2-\|\bE_{\cA}(x)\|_2^2
 &\leq \frac{4mt^2}{L^2}+\frac{1}{L}\leq \frac{4(L+1)}{L^2}+\frac{1}{L},\\
 \|\bE_{\cD}(V_LxV_L^*)-\tau(x)1\|_2
 &\leq \left(1-\frac{t^2}{4}\right)^m+\frac{1}{L}\leq e^{-\frac{L}{4}}+\frac{1}{L} .
 \end{aligned}
\]
Let $\cP$ increase to generate $\cA$ and $K$ increase to an
$L^2$-dense subset of the unit ball as $L\to\infty$.
Then $\Psi(x)=(V_LxV_L^*)_\omega$ fixes $\cA$ and
$\bE_{\cD}\Psi(x)=\tau(x)1$. The projection of $\bE_{\cA^\omega}\Psi(x)$
onto $L^2(\cA)$ is $\bE_{\cA}(x)$, while the first estimate gives
$\|\bE_{\cA^\omega}\Psi(x)\|_2\leq\|\bE_{\cA}(x)\|_2$. Thus $\bE_{\cA^\omega}\Psi=\bE_{\cA}$,
and Corollary~\ref{cor:mixing} yields $\delta^2\in\cC(\cR)$.

Thus $\cE(\cR)=\cC(\cR)$. By the corner description at the beginning
of this section, $\sqrt{\cC(\cR)}$ is closed under addition.
Multiplicative closure follows from that of $\cC(\cR)$, and
$1\in\cC(\cR)$. This proves the semiring assertion.
\end{proof}

\section*{Declaration of generative AI use}
During the preparation of this work, the authors used generative AI
tools to improve the language and readability of the manuscript and
to assist with developing and checking mathematical arguments.
The authors reviewed and revised the AI-assisted content and verified
the mathematical statements and proofs. The authors take full
responsibility for the accuracy and integrity of the manuscript.

\bibliographystyle{abbrv}
\bibliography{alg}

@article{Bisch,
  author  = {Bisch, Dietmar},
  title   = {An example of an irreducible subfactor of the hyperfinite
             {$\mathrm{II}_1$} factor with rational, noninteger index},
  journal = {\href{https://doi.org/10.1515/crll.1994.455.21}{J. Reine Angew. Math.}},
  volume  = {455},
  year    = {1994},
  pages   = {21--34},
  doi     = {10.1515/crll.1994.455.21}
}

@misc{BC,
  author        = {Bisch, Dietmar and C{\'a}ceres, Julio},
  title         = {New hyperfinite subfactors with infinite depth},
  year          = {2025},
  archivePrefix = {arXiv},
  eprint        = {2509.00227},
  howpublished  = {\href{https://arxiv.org/abs/2509.00227}{arXiv:2509.00227}}
}

@article{BV,
  author  = {Brothier, Arnaud and Vaes, Stefaan},
  title   = {Families of hyperfinite subfactors with the same standard
             invariant and prescribed fundamental group},
  journal = {\href{https://doi.org/10.4171/JNCG/207}{J. Noncommut. Geom.}},
  volume  = {9},
  number  = {3},
  year    = {2015},
  pages   = {775--796},
  doi     = {10.4171/JNCG/207}
}

@article{DV,
  author  = {Deprez, Steven and Vaes, Stefaan},
  title   = {A classification of all finite index subfactors for a class of
             group-measure space {$\mathrm{II}_1$} factors},
  journal = {\href{https://doi.org/10.4171/JNCG/85}{J. Noncommut. Geom.}},
  volume  = {5},
  number  = {4},
  year    = {2011},
  pages   = {523--545},
  doi     = {10.4171/JNCG/85}
}

@article{Jones,
  author  = {Jones, Vaughan F. R.},
  title   = {Index for subfactors},
  journal = {\href{https://doi.org/10.1007/BF01389127}{Invent. Math.}},
  volume  = {72},
  year    = {1983},
  pages   = {1--25},
  doi     = {10.1007/BF01389127}
}

@article{JMS,
  author        = {Jones, Vaughan F. R. and Morrison, Kim and Snyder, Noah},
  title         = {The classification of subfactors of index at most $5$},
  journal       = {\href{https://doi.org/10.1090/S0273-0979-2013-01442-3}{Bull. Amer. Math. Soc. (N.S.)}},
  volume        = {51},
  year          = {2014},
  pages         = {277--327},
  doi           = {10.1090/S0273-0979-2013-01442-3},
  archivePrefix = {arXiv},
  eprint        = {1304.6141},
  url           = {https://arxiv.org/abs/1304.6141}
}

@article{PP,
  author  = {Pimsner, Mihai and Popa, Sorin},
  title   = {Entropy and index for subfactors},
  journal = {\href{https://doi.org/10.24033/asens.1504}{Ann. Sci. {\'E}cole Norm. Sup. (4)}},
  volume  = {19},
  year    = {1986},
  pages   = {57--106},
  doi     = {10.24033/asens.1504}
}

@article{Popa,
  author  = {Popa, Sorin},
  title   = {{$W^*$}-representations of subfactors and restrictions on the {Jones} index},
  journal = {\href{https://doi.org/10.4171/LEM/1055}{Enseign. Math.}},
  volume  = {69},
  year    = {2023},
  pages   = {149--215},
  doi     = {10.4171/LEM/1055}
}

@article{JonesPA,
  author  = {Jones, Vaughan F. R.},
  title   = {Planar algebras, {I}},
  journal = {\href{https://doi.org/10.53733/172}{New Zealand J. Math.}},
  volume  = {52},
  year    = {2021},
  pages   = {1--107},
  doi     = {10.53733/172}
}

@article{BCF,
  author  = {Brannan, Michael and Chirvasitu, Alexandru and Freslon, Amaury},
  title   = {Topological generation and matrix models for quantum reflection groups},
  journal = {\href{https://doi.org/10.1016/j.aim.2020.106982}{Adv. Math.}},
  volume  = {363},
  pages   = {106982},
  year    = {2020},
  doi     = {10.1016/j.aim.2020.106982},
  eprint  = {1808.08611},
  archivePrefix = {arXiv}
}

@article{Connes,
  author  = {Connes, Alain},
  title   = {Classification of injective factors. {Cases}
             {$\mathrm{II}_1$}, {$\mathrm{II}_\infty$},
             {$\mathrm{III}_\lambda$}, {$\lambda\ne 1$}},
  journal = {\href{https://doi.org/10.2307/1971057}{Ann. of Math. (2)}},
  volume  = {104},
  number  = {1},
  year    = {1976},
  pages   = {73--115},
  doi     = {10.2307/1971057}
}

@misc{Tomatsu,
  author = {Tomatsu, Reiji},
  title  = {Centrally free actions of amenable {$C^*$}-tensor categories
            on von {Neumann} algebras},
  year   = {2018},
  note   = {\href{https://arxiv.org/abs/1812.04222}{arXiv:1812.04222}},
}

@misc{Burns,
  author       = {Burns, Michael},
  title        = {Subfactors, planar algebras and rotations},
  year         = {2011},
  howpublished = {\href{https://arxiv.org/abs/1111.1362}{arXiv:1111.1362}}
}

@phdthesis{Schou,
  author = {Schou, John Kehlet},
  title  = {Commuting squares and index for subfactors},
  school = {Odense University},
  year   = {1990},
  note   = {\href{https://arxiv.org/abs/1304.5907}{arXiv:1304.5907}}
}

@phdthesis{Stojanovic,
  author = {Stojanovic, Hrvoje},
  title  = {New examples of irreducible subfactors of the hyperfinite
            {$\mathrm{II}_1$} factor with rational, non-integer index},
  school = {\href{https://ir.vanderbilt.edu/items/5aa0dfdc-3307-4a03-afe4-14f35cffd5be}{Vanderbilt University}},
  year   = {2021}
}

@article{VaesOuter,
  author  = {Vaes, Stefaan},
  title   = {Strictly outer actions of groups and quantum groups},
  journal = {\href{https://doi.org/10.1515/crll.2005.2005.578.147}{J. Reine Angew. Math.}},
  volume  = {578},
  year    = {2005},
  pages   = {147--184},
  doi     = {10.1515/crll.2005.2005.578.147}
}

@article{VaesBimodules,
  author  = {Vaes, Stefaan},
  title   = {Explicit computations of all finite index bimodules for a family
             of {$\mathrm{II}_1$} factors},
  journal = {\href{https://doi.org/10.24033/asens.2081}{Ann. Sci. {\'E}cole Norm. Sup. (4)}},
  volume  = {41},
  number  = {5},
  year    = {2008},
  pages   = {743--788},
  doi     = {10.24033/asens.2081}
}

@article{VaesTrivial,
  author  = {Vaes, Stefaan},
  title   = {Factors of type {$\mathrm{II}_1$} without non-trivial finite
             index subfactors},
  journal = {\href{https://doi.org/10.1090/S0002-9947-08-04585-6}{Trans. Amer. Math. Soc.}},
  volume  = {361},
  number  = {5},
  year    = {2009},
  pages   = {2587--2606},
  doi     = {10.1090/S0002-9947-08-04585-6}
}

@misc{WW,
  author       = {Wan, Jincheng and Wu, Jinsong},
  title        = {A half-line of indices of irreducible subfactors
                  of the hyperfinite {$\mathrm{II}_1$} factor},
  year         = {2026},
  howpublished = {\href{https://arxiv.org/abs/2612.20589v2}{arXiv:2612.20589v2}}
}
\end{document}